\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=23mm,headheight=14pt,headsep=9mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,array,xcolor,fancyhdr,titlesec}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{ink}{HTML}{152E44}
\definecolor{sea}{HTML}{006660}
\definecolor{slate}{HTML}{415A6B}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
 pdftitle={Nonexistence of distinct covers with minimum modulus 6 and LCM 45 times a power of two},
 pdfsubject={A Lean 4 proof of HKLT Problem 2},
 pdfauthor={Daniel Cahill (research direction) with AI assistance}}
\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{11pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}\newtheorem{prop}[theorem]{Proposition}
\newcommand{\D}{\mathcal D}
\newcommand{\Z}{\mathbb Z}

\newcommand{\name}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\ct}[1]{\par\smallskip\noindent{\small\bfseries\color{sea}#1}\par\nobreak}
\renewcommand{\arraystretch}{1.08}
\begin{document}
\thispagestyle{first}
\noindent{\color{sea}\small\textsc{Number theory \enspace / \enspace Formal proof}}\hfill
{\color{slate}\small MSC 2020 \enspace 11A07}
\par\noindent{\color{sea}\rule{\linewidth}{.65pt}}\par\vspace{7pt}
{\raggedright\color{ink}\fontsize{22}{26}\selectfont\bfseries
Nonexistence of distinct covers with\\
minimum modulus 6 and LCM \(45\cdot 2^a\)\par}
\vspace{6pt}
\noindent{\large Daniel Cahill}\quad{\color{slate}Research direction}\par
\vspace{9pt}
\noindent\name{Abstract}We prove that no positive integer \(a\) admits a finite distinct covering
of the integers with least modulus \(6\) and least common multiple \(45\cdot2^a\).
This answers Problem~2 of Harrington, Klein, Lowrance and Trifonov.
At a fixed binary depth, the uncovered odd residues form subsets of a 45-point set.
Assigning weight to these points yields a strict upper bound on what any finite
sequence of deeper congruences can cover. A finite certificate reduces
all early placements to fifteen pairs of subsets and one exceptional pair. We resolve the exception by placing the class modulo~12.
The complete proof is formalized in Lean~4, including the soundness of the
finite checker and the evaluation of its literal certificates.

\section{The finite question}
A \emph{distinct covering system} is a finite collection of congruence classes
whose union is \(\Z\) and whose moduli are pairwise distinct integers greater
than one. Write \(m\) for the least modulus and \(L\) for the least common
multiple of the moduli. In \cite[\S2, Problem~2, p.~6]{hklt}, the authors ask
whether there exists a positive integer \(a\) for which \(m=6\) and
\(L=2^a3^2 5\) are possible. They conjecture a negative answer and restate it
after the proof of their Theorem~1.10 on p.~13. We follow these explicit
statements. In the notation \(L=2^a3^b5^c\), the problem fixes
\((b,c)=(2,1)\). The abstract of version~1 lists \(b=c=1\) as the
exception, although Theorem~1.8(i) requires \(b\ge2\) for \(a\ge b\ge c\).

\begin{theorem}\label{main}
For every integer \(a\ge 1\), no distinct covering system has \(m=6\)
and \(L=45\cdot2^a\).
\end{theorem}

Klein's lower bound \(L\ge 5040\) when \(m=6\) \cite[Theorem~4]{klein}
already excludes \(a\le6\). The fixed-exponent calculations in
\cite[\S6, p.~18]{hklt} give further evidence. Our proof is uniform in
\(a\) and makes no assertion about the optimal number of uncovered residues.

\subsection*{Scope}
Theorem~1.10 of \cite{hklt} concerns a strong infinite system with
\(m=6\), \(b\le2\) and \(c\le1\). Distinctness forces unbounded binary
exponents there. Our argument uses a last binary level and hence does
not address that construction. Problems~1, 3 and 4 and the exponent
permutation conjecture \cite[Conjecture~1.4]{hklt} are separate questions.

\subsection*{How the finite proof works}
A global assignment gives two sets of odd residues at the first binary
split. We retain only enough of these sets to certify impossibility.
Each step of the reduction specifies a subset for every possible placement
of one class. Containment and changes of coordinates are checked locally.
This avoids any assumption that a list of representatives is exhaustive.

\par\medskip
\noindent\name{Research disclosure}Daniel Cahill directed the research. AI models
developed the mathematical arguments, wrote the Lean formalization and the
independent checks, performed the verification and drafted the manuscript.
There has been no human expert peer review. No absolute priority is claimed.

\clearpage
\linespread{1.055}\selectfont
\section{One assignment on the entire CRT product}\label{setup}
Write \(Y=\Z/45\Z\), identified with \(0,\ldots,44\). List the positive
divisors of 45 in the order \(\D=(1,3,5,9,15,45)\). For \(d\in\D\), put
\(C_{d,r}=\{y\in Y:y\equiv r\pmod d\}\). A \emph{label} \((i,d)\)
denotes the modulus \(2^i d\). All moduli of a system in Theorem~\ref{main}
divide \(45\cdot2^a\) and so have this form with \(0\le i\le a\).
The constraint \(2^i d\ge6\) gives the eligible odd parts
\[
  \D_0=(9,15,45),\qquad \D_1=\D_2=(3,5,9,15,45),\qquad
  \D_i=\D\quad(i\ge3).
\]

\begin{lemma}\label{crt}
A system as in Theorem~\ref{main} gives a single function
\(f(i,d)=(u_{i,d},v_{i,d})\) such that, for every \(x\in\mathbb N\)
and \(y\in Y\), there is an eligible label with \(i\le n=\max(a,2)\) and
\begin{equation}\label{hit}
 x\bmod 2^i=u_{i,d},\qquad y\bmod d=v_{i,d}.
\end{equation}
\end{lemma}
\begin{proof}
For each modulus in the system use its unique residue \(t\in\Z\)
and set \(f(i,d)=(t\bmod2^i,t\bmod d)\). Give all other labels
the pair \((0,0)\). For arbitrary integers \(z,t\), congruence modulo
\(2^i d\) is equivalent to congruence modulo both factors. Indeed,
\(2\cdot23\equiv1\pmod d\) permits cancellation of every factor of two
when \(d\mid 2^i q\). This works for negative differences as well.

Every pair of coordinates has a representative. Choose \(z=x+2^a q\)
with \(q\ge0\) and \(z\equiv y\pmod{45}\). At exponent zero take
\(q=45+y-(x\bmod45)\). In passing from one exponent to the next,
replace \(q\) by \(23q\), which preserves the residue modulo 45.
A class covering \(z\) gives \eqref{hit} since \(2^i\mid2^a\) and
\(d\mid45\). This already works with \(i\le a\), so the same function
works with \(i\le n\). In particular no change to the original LCM
is assumed when \(a=1\).
\end{proof}

\subsection*{What is gained by the reduction}
A choice of one prefix \(u<2^i\) and one residue \(v<d\) specifies
exactly one class modulo \(2^i d\), by the same lifting and cancellation
arguments. We may therefore fill every missing label. There are
\(3+5+5+6(n-2)=6n+1\) eligible labels through depth \(n\ge2\).
A putative cover may have used fewer. In particular, we do not
prescribe a cardinality for the original system.

For example, the residue \(-1\) modulo \(12\) gives the pair
\((3,2)\) at label \((2,3)\). It meets exactly those points with
\(x\equiv3\pmod4\) and \(y\equiv2\pmod3\). It cannot be placed a
second time in another binary node.

\subsection*{Binary prefixes}
At depth \(k\) the node \(j\) consists of all \(x\equiv j\bmod 2^k\),
\(0\le j<2^k\). Prefixes are read from the least significant bit.
Each node carries a mask \(M_j\subseteq Y\) of points still to be
covered. At a split, copy \(M_j\) to \(j\) and \(j+2^k\). An eligible
label at the new depth deletes \(C_{d,v}\) from one node \(u\). All
descendants use this same choice. A label can miss every remaining
point. Empty masks and repeated masks are allowed.

\par\smallskip
\noindent\name{Formal statement}\texttt{Covers} places the function \(f\)
outside both point quantifiers. Its values are arbitrary natural pairs.
A value outside the canonical ranges cannot give a hit. Proving
\texttt{no\_configuration} for all such functions at all \(n\ge2\)
therefore suffices by \texttt{reduceCRT}.

\clearpage
\section{The strict finite-tail inequality}\label{capacity}
At a cut of the tree give the residual atoms \((j,y)\) nonnegative integer
weights \(w_{j,y}\), zero off the masks. Put \(W=\sum_{j,y}w_{j,y}>0\).
Choose upper bounds \(A_d\) such that
\[
  \sum_{y\in C_{d,r}}w_{j,y}\ \le\ A_d
  \quad\text{for all }j,\ d\in\D,\ 0\le r<d,\qquad
  B=\sum_{d\in\D}A_d .
\]
In particular \(A_1>0\). A completion must cover every extension of
each positive atom. Only one global class of each type \((i,d)\) is
available.

\begin{lemma}[Finite capacity]\label{tail}
After all labels at depth \(k\) have been used, even allowing all six
types at every later depth, a finite completion requires \(W<B\).
If labels of types \(R\subseteq\D\) remain at the current depth, it
requires
\begin{equation}\label{partial}
 W < B+\sum_{d\in R} A_d .
\end{equation}
\end{lemma}
\begin{proof}
Suppose \(W\ge B\) at a completed depth. Copy weights unchanged to
both children. The mass becomes \(2W\) while the same bounds hold
in each node, since a child has just one parent. Deleting a class of
type \(d\) at this depth removes at most \(A_d\) in total. Later
deletions can only reduce each class sum. After the whole depth the
mass is at least \(2W-B\ge B>0\) and the original bounds still hold.

Induct on the number of depths left. At the final cut there is a
surviving atom \((j,y)\). Taking \(x=j\) witnesses that its extensions
have not all been covered. This includes a tail of length zero.
For an incomplete level, first use the remaining labels there.
If \eqref{partial} fails, their deletions leave mass at least \(B\).
The completed-level argument applies.
\end{proof}

\subsection*{Two applications at depth two}
For weights on the two parity masks after depth one, split once. The
new mass is \(2W\), and \(R=\D\setminus\{1\}\) since \(4<6\).
Hence a completion requires
\begin{equation}\label{first}
 2W < A_1+2(A_3+A_5+A_9+A_{15}+A_{45}).
\end{equation}
If we place modulus 12 first and choose new weights of mass \(W'\)
on its survivors, then \(R=\D\setminus\{1,3\}\). With bounds for
these new weights the condition is
\begin{equation}\label{second}
 W' < A_1+A_3+2(A_5+A_9+A_{15}+A_{45}).
\end{equation}

\noindent\name{Why the limit is insufficient}After \(h\) further levels the
same recurrence gives mass at least \(2^h(W-B)+B\) from a completed
cut, by induction. At equality the lower bound is \(B>0\) for every
finite \(h\), while its ratio to \(2^h\) tends to zero. A bound on
limiting density alone would lose the contradiction.
\par\smallskip
\noindent\name{Formalization}In Lean the weight of an atom is the number of its occurrences in a list.
\texttt{strictAfter} proves the completed-level bound, \texttt{strictTail}
proves \eqref{partial} for the two required choices of \(R\), and
\texttt{strictFirst} proves \eqref{first}. The strict sign is essential.
Every certificate below attains equality in the corresponding bound.

\clearpage
\section{Reducing the early choices}\label{sym}
Store a pair \(s=(s_0,s_1)\) of masks, for even and odd \(x\) respectively.
Initially both are \(Y\). The list \(\mathcal L\) of early labels, in order, is
\[
 (0,9),(0,15),(0,45),(1,3),(1,5),(1,9),(1,15),(1,45).
\]
Call \((\mathcal L,s)\) \emph{feasible} if some \(n\ge2\) and a single \(f\) cover
every \((x,y)\) with \(y\in s_{x\bmod2}\) using labels from \(\mathcal L\) or
eligible labels of depths \(2,\ldots,n\). We will shorten \(\mathcal L\) at each step.
The masks may specify only a subset of the remaining obligations.

\subsection*{Containment}
If \(s\) is feasible then every componentwise subset \(w\subseteq s\) is
feasible for the same \(\mathcal L\). In particular, if the first label has been
assigned a class \(c\), every \(w\subseteq s\) disjoint from \(c\) can be
covered by the remaining labels alone. Indeed, the hit on any point
of \(w\) must come from another label. We use this implication in one
direction only. An impossible subset rules out its superset.

\subsection*{Symmetries of a continuation}
Write \(y\) as \((r,c)=(y\bmod9,y\bmod5)\). A row group consists of
the three rows \(g,g+3,g+6\), with \(0\le g<3\). A mask is encoded by
the integer \(\sum_{(r,c)\in M}2^{5r+c}\). Its bits are read from zero.

\begin{center}\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Odd label \(d\)&1&3&5&9&15&45\\
\midrule
Shape & grid & row group & column & row & group in a column & cell\\
Cardinality &45&15&9&5&3&1\\
\bottomrule
\end{tabular*}
\end{center}
We use 22 transpositions. Ten exchange columns throughout the grid,
nine exchange two rows within one group, and three exchange two
groups, preserving the position within each group. Each preserves the
six partitions displayed above. For an involution \(\sigma\) of this kind
the image of a class \(C_{d,v}\) is \(C_{d,\sigma(v)\bmod d}\).
Lean proves the action on an arbitrary mask by a bit identity and
checks the corresponding residue identity
\(\sigma(\sigma(y)\bmod d)\bmod d=y\bmod d\) on the finite grid.

While an odd modulus remains, apply the same permutation to both
masks. A class at depth zero acts on both. Once all remaining labels
have \(i\ge1\), use independent permutations on the two masks.
For a label assigned to \(u\bmod 2^i\), change its odd residue by the
permutation for parity \(u\bmod2\). Every hit by that label has this
parity, so one transformed class suffices for all of its hits.

We can also interchange the masks. Covering \((x+1,y)\) before the
interchange gives a cover of \((x,y)\) after subtracting one modulo
\(2^i\) from each assigned binary residue. Thus every allowed operation
transports feasibility using one global assignment. Reversing the
operations gives the converse.

\subsection*{A global constraint}
For instance, an unused modulus 9 places one row across both parities.
Moving that row differently on the two sides could turn it into two
different rows, which one class modulo 9 cannot cover. By contrast,
a modulus 18 chooses only one parity and one row. The feasibility
predicate records exactly which labels remain, so the checker can
enforce the shared action until the last odd modulus is removed.

\clearpage
\section{An exhaustive certificate for eight placements}\label{graph}
There are nine layers. The first consists of \((Y,Y)\) and the last of
the sixteen pairs in \S\ref{table}. At each intermediate layer every
vertex is a pair \(s\) with the same suffix of early labels still to use.
For the next label \((i,d)\) a placement is a choice \(0\le b<2^i\),
\(0\le r<d\). Its two masks \(c\) contain \(C_{d,r}\) at precisely
the parities congruent to \(b\bmod 2^i\), and are empty elsewhere.

\begin{prop}[Local certificate rule]\label{rule}
Suppose every vertex of the next layer is infeasible for the shorter list.
Give the current vertex \(s\) a list of edges \((w,g,t)\), where \(s'_t\) is vertex \(t\) of the next layer. It suffices to check
\begin{align*}
 &\text{for every edge,}\quad w\subseteq s,\quad
      g\text{ is allowed},\quad g(w)=s'_t,\\
 &\text{for every placement }c,\quad
      \text{some edge has }w\cap c=(\varnothing,\varnothing).
\end{align*}
Then \(s\) is infeasible for the current list.
\end{prop}
\begin{proof}
Assume feasibility and use the placement of the first label in a
witnessing assignment. If it is out of range, take the reduced residues,
since the original hit set is empty. Choose the disjoint edge supplied
for this placement. By containment, \(w\) is feasible after dropping the
label. By transport, \(s'_t\) is feasible there as well, a contradiction.
\end{proof}

\noindent\name{Example}At the root, placing residue zero modulo 9 removes
the first five bits on both sides. The first edge takes the whole
surviving pair \((2^{45}-32,2^{45}-32)\) to vertex zero of layer 1 by
the identity. Each of the other eight placements removes another row.
At most one group exchange and one within-group row exchange bring its complement to the same target.
\ct{Certificate sizes \enspace Each placement is tested at every source vertex}
\begin{center}\small
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}r r r r r r@{}}
\toprule
Layer & Modulus & Sources & Targets & Edges & Placements\\
\midrule
0&9&1&1&9&9\\
1&15&1&2&15&15\\
2&45&2&8&75&90\\
3&6&8&8&48&48\\
4&10&8&16&80&80\\
5&18&16&74&208&288\\
6&30&74&582&1,492&2,220\\
7&90&582&16&3,296&52,380\\
\midrule
Total&&692&&5,223&55,130\\
\bottomrule
\end{tabular*}
\end{center}
\noindent\name{Exact evaluation}The files \texttt{Layers.lean} and
\texttt{Proof*.lean} give the vertices and every edge. The first three
layers use a shared sequence of generators. The other five use two
sequences and an optional interchange. The kernel checks 38 blocks of rows
with \texttt{decide +kernel}. The theorem \texttt{rows\_sound} proves
Proposition~\ref{rule} for a block, including all target lookups.
\texttt{Complete.lean} joins the blocks in order. One edge can serve
many placements. No completeness assumption about orbits is needed.

\clearpage
\section{Fifteen pairs of unit-weight supports}\label{table}
Give weight one to each set bit of \(P=(P_0,P_1)\) and zero elsewhere.
Here \(W=|P_0|+|P_1|\), so a point common to both masks contributes twice. The entry \(A_d\) is the largest count in a single
class of type \(d\) at a single parity. Every row below satisfies
\[
  2W=A_1+2(A_3+A_5+A_9+A_{15}+A_{45}).
\]
Thus \eqref{first} fails for every row, independently of \(n\).
The masks are in decimal with bit \(5(y\bmod9)+(y\bmod5)\)
representing the point \(y\).

\ct{Table 1 \enspace The first fifteen vertices of the last layer}
\begin{center}\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}r r r r c@{}}
\toprule
 & \(P_0\) & \(P_1\) & \(W\) & \((A_1,A_3,A_5,A_9,A_{15},A_{45})\)\\
\midrule
1 & \texttt{8864947765248} & \texttt{8864947765248} & 8 & \((4,2,1,1,1,1)\) \\
2 & \texttt{4536628413440} & \texttt{8864947766272} & 11 & \((6,3,2,1,1,1)\) \\
3 & \texttt{4432473359360} & \texttt{9073256859680} & 12 & \((8,3,2,1,1,1)\) \\
4 & \texttt{8830586980352} & \texttt{9073256859680} & 12 & \((8,3,2,1,1,1)\) \\
5 & \texttt{5600704462848} & \texttt{10174783913984} & 13 & \((8,3,2,2,1,1)\) \\
6 & \texttt{10170690175008} & \texttt{18795179540480} & 14 & \((8,4,2,2,1,1)\) \\
7 & \texttt{9930165714944} & \texttt{19248240918656} & 15 & \((10,4,2,2,1,1)\) \\
8 & \texttt{10037543108609} & \texttt{10101964406784} & 16 & \((10,4,3,2,1,1)\) \\
9 & \texttt{10101767274560} & \texttt{17905188089856} & 16 & \((10,4,2,2,2,1)\) \\
10 & \texttt{3401714761728} & \texttt{10177034256544} & 18 & \((12,4,3,2,2,1)\) \\
11 & \texttt{5600639451168} & \texttt{19043991093252} & 18 & \((12,4,3,2,2,1)\) \\
12 & \texttt{9998851641344} & \texttt{11206949767264} & 21 & \((14,5,4,2,2,1)\) \\
13 & \texttt{10136324146176} & \texttt{12340856750081} & 22 & \((14,5,4,3,2,1)\) \\
14 & \texttt{7909422563427} & \texttt{12335380955136} & 27 & \((18,6,6,3,2,1)\) \\
15 & \texttt{9895839537152} & \texttt{22657648408960} & 27 & \((20,7,4,3,2,1)\) \\
\bottomrule
\end{tabular*}
\end{center}

\noindent\name{A direct check}In row 1 each mask selects the four grid
points \((4,0),(5,2),(7,1),(8,3)\). All rows and columns are distinct.
Each of the two occupied groups contains two points. Thus the six maxima are \(4,2,1,1,1,1\)
and the right side of \eqref{first} is \(4+2\cdot6=16=2W\).

\subsection*{What the certificate proves}
The checker lifts both masks to their two children, so that each listed
weight occurs twice at depth two. For each of the four nodes and each
\(d\), it counts the lifted mass in every residue \(0,\ldots,d-1\).
Every count must be at most the corresponding \(A_d\). It also checks
positive total mass, membership of every atom in its parent and the
non-strict reverse of \eqref{first}. Counts at other nodes or other
residue indices vanish. The proof only needs upper bounds on the
counts, so no additional hypothesis about attaining the maxima enters.

The sixteenth and last vertex has the decimal masks
\begin{equation}\label{exception}
  E=(X,Y')=(16595754680352,\ 35167191694343).
\end{equation}
For this vertex we choose the supports after one further placement.
\clearpage
\section{The exceptional pair}\label{exceptionproof}
The sets below list ordinary residues \(y\bmod45\). Decode a bit in row \(r\), column \(c\) by \(y=10r+36c\bmod45\).
Then \(X=\{8,10,16,17,25,26,35,40\}\), while \(Y'\) is the complement in
\(Y\) of \(\{1,9,10,18,19,24,28,37,39\}\).
Duplicate the pair into \((X,X,Y',Y')\). Place the class modulo \(12=4\cdot3\).
It selects one child and deletes residue \(r\bmod3\) there. In the display the affected child is listed first within its pair.

The remaining odd parts at depth two are \(5,9,15,45\). Hence the adjusted
coefficients of Lemma~\ref{tail} are \((1,1,2,2,2,2)\). Define
\[
\begin{aligned}
 P&=\{16,17,40\},& V&=\{0,8,12,34,41\},\\
 U_0&=\{11,22,23,25\},& U_1&=\{0,8,12,14\},\\
 U_2&=\{12,16,33,40\},& T&=\{0,12,13,16,20,29,33,34,41\}.
\end{aligned}
\]
\ct{Table 2 \enspace Unit weights after the placement of modulus 12}
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l l c r c@{}}
\toprule
Hit & \(r\) & Supports in child order & \(W'\) & \(A\)\\
\midrule
\(Y'\)& any & \((P,P,U_r,U_0)\)&14&\((4,2,1,1,1,1)\)\\
\(X\)& \(0,2\)& \((\{16,40\},P,V,V)\)&15&\((5,2,1,1,1,1)\)\\
\(X\)& \(1\)& \((\{26,35\},\{8,16,17,25\},T,T)\)&24&\((9,3,2,2,1,1)\)\\
\bottomrule
\end{tabular*}
\end{center}
\noindent Each \(U_r\) avoids residue \(r\bmod 3\). In the second row both affected
points are \(1\bmod3\), and in the last row both are \(2\bmod3\).
Thus the weights are supported on residual points. Counting by residue
within each set gives the displayed maxima. For example, in the first
row all four sets have distinct residues internally modulo \(5\) and
modulo \(9\), and no residue modulo \(3\) occurs more than twice.
In each row \(W'=A_1+A_3+2(A_5+A_9+A_{15}+A_{45})\).

\noindent\name{All twelve placements}In binary order the children are
\(X,Y',X,Y'\) at \(0,1,2,3\). For affected child \(j\) its sibling is
\((j+2)\bmod4\). The checker tests every \(j<4\) and every \(r<3\).
For a noncanonical assignment it avoids the reduced class as well.
By \eqref{second} each of the twelve supports makes completion impossible.

\subsection*{One placement in binary order}
Suppose the class is \(5\bmod12\). It chooses \(j=1\) and \(r=2\).
The four supports at binary residues \(0,1,2,3\) are
\((P,U_2,P,U_0)\). The points \(12,16,33,40\) of \(U_2\) all avoid
\(2\bmod3\). The mass is \(3+4+3+4=14\) and the permitted threshold is
\(4+2+2(1+1+1+1)=14\). The strict inequality therefore fails.

\begin{proof}[Proof of Theorem~\ref{main}]
The fifteen pairs of Table~1 and the exceptional pair are all infeasible
with empty early list. Apply Proposition~\ref{rule} backwards through the
eight layers of \S\ref{graph}. The full pair \((Y,Y)\) is infeasible with
the initial list. Yet every assignment in Lemma~\ref{crt} would make
that pair feasible, since each eligible label is early or has depth at
least two. This contradiction includes \(n=2\), when there is no deeper
tail, and therefore covers \(a=1\) as well.
\end{proof}

\clearpage
\section{Formal statement and reproduction}\label{reproduce}
A system is a list of pairs \((q,t)\) with natural modulus \(q\) and
integer residue \(t\). No bound on list length or residue size is present.
The list of moduli must be duplicate-free, contain 6, have all entries at
least 6 and have LCM \(45\cdot 2^a\). The LCM is a right fold with
initial value 1. Coverage means that every \(z\in\Z\) has a witness
in the list with \(z\bmod q=t\bmod q\), using Euclidean remainders.
The final statement in \texttt{HKLT.lean} is
\[
  \forall\, a:\mathbb N,\quad 1\le a\ \longrightarrow\
  \neg\exists\,s:\operatorname{List}(\mathbb N\times\Z),\
  \texttt{HKLT.System}\ a\ s .
\]
It is named \texttt{HKLT.problem2}. The theorem
\texttt{HKLT.problem2\_explicit} expands the predicate in full.

\ct{Proof dependencies \enspace Files within the HKLT directory}
\begin{center}\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Source modules & Mathematical content\\
\midrule
\texttt{Base, CRT, State, Start} & Global assignment and the initial pair\\
\texttt{Tail} & Strict bounds at arbitrary finite depth\\
\texttt{Move, Transport, Turn} & Odd permutations and parity interchange\\
\texttt{Placement, Checker} & Exhaustive local rule and soundness\\
\texttt{Layers, Proof*, Complete} & The literal graph and its verified composition\\
\texttt{Seeds, Support} & Both tables and the exceptional placement test\\
\bottomrule
\end{tabular*}
\end{center}

\noindent\name{Verification}With Lean 4.19.0 \cite{lean} installed, extract the
companion project into a fresh directory. From its root run
\begin{quote}\small\ttfamily
lake build\\
lake env lean --trust=0 Audit.lean\\
lake env lean --trust=0 --run Replay.lean
\end{quote}
The proof uses Lean's standard library. The project has no external package
dependencies. The axiom report for both final statements lists only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The additional replay sends the proof dependencies above the standard
library back through the same kernel. The independent Python checks read
the actual source literals and have no role in the derivation. The larger
collection of 24,623 integer certificates is unnecessary for this proof.

\par\smallskip
\noindent\name{Independent arithmetic}The two optional checks use Python.
The first, \texttt{literal\_check.py}, recounts both tables.
The second, \texttt{graph\_check.py}, works with
subsets of \(\Z/90\Z\), reconstructing each early class by congruence and
each permutation by its action on points. It checks every edge and every
placement in the table of \S\ref{graph}. Build logs, checksums and
negative tests accompany the sources.

\end{document}